\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The largest coefficient of the distance characteristic polynomial of a block graph}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{question}[theorem]{Question}

\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\DeclareMathOperator{\tr}{tr}

\tikzset{
  dot/.style={circle, fill, inner sep=0pt, minimum size=1.7mm},
  small dot/.style={circle, fill, inner sep=0pt, minimum size=1.2mm}
}

\title[The largest coefficient for block graphs]{The largest coefficient of the distance
characteristic polynomial of a block graph}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A block graph is a connected graph in which every block is complete. Let $D$ be the distance matrix of a block graph with
$n\ge3$ vertices, and let $c_k$ be the coefficient of $x^k$ in $\det(D-xI)$. Abiad, Brimkov, Hayat, Khramova and Koolen
proved that the sequence $|c_0|,\dots,|c_{n-2}|$ is unimodal, and asked whether its peak always lies between
$\lfloor n/3\rfloor$ and $\lfloor n/2\rfloor$. We show that it does; the upper half of this was proved before in a manuscript of Omar. More precisely, every index of a largest term lies between
$\lfloor n/3\rfloor$ and $\lfloor (n-1)/2\rfloor$. For every $n$ both bounds are attained, the lower one by the star and the
upper one by the complete graph. The lower bound rests on the inequality
$\operatorname{tr}(I-D)^{-1}\ge \frac n3-\frac2{3(n-2)}$ for $n\ge4$, in which equality holds only for the star and for $K_4$. We
prove it by induction: we take away vertices, or move pendant vertices from one vertex of a block to another, and
follow the change of the trace. The proofs are elementary and use no computer.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a connected graph with $n$ vertices. Its \emph{distance matrix} $D$ has the entries $d(u,w)$, the
number of edges on a shortest path from $u$ to $w$. We write
\[
  \det(D-xI)=\sum_{k=0}^{n}c_kx^k .
\]
Graham and Lov\'asz \cite{GL} studied these numbers for trees. They conjectured that, after division by certain powers of
two, the absolute values of $c_0,\dots,c_{n-2}$ increase up to the index $\fl{n/2}$ and decrease from there on. Collins
\cite{Collins} proved this for stars and found that for paths the maximum is at another place. Aalipour et al.\ \cite{Aalipour} proved
for every tree that the sequence first increases and then decreases, that is, it is \emph{unimodal}. They also state the conjecture of Collins and Shor
\cite[Conjecture 1.2]{Aalipour}: for trees, and after the division, the maximum lies between $\fl{n/2}$ and $\lceil n-n/\sqrt5\rceil$. Several recent manuscripts treat this
conjecture \cite{Conjectura,Eriksson,Omar,Vazquez}. Jana, Mahato and Sivasubramanian \cite{JMS} study the place of the maximum for two other distance matrices of trees.

A \emph{block graph} is a connected graph in which every block is a complete graph. Trees and complete graphs are block
graphs. Abiad, Brimkov, Hayat, Khramova and Koolen \cite[Theorem 4.2]{ABHKK} proved that for every block graph the sequence
$|c_0|,\dots,|c_{n-2}|$, now without any division, is unimodal. (The other two coefficients are $c_{n-1}=0$ and $c_n=(-1)^n$. We
cite \cite{ABHKK} with the numbers of the arXiv version.) They determined the place of the maximum, the \emph{peak}, for several families of small
diameter. For windmill graphs, which consist of $b$ complete graphs of the same size with one common vertex, \cite[Theorem 4.3]{ABHKK} gives the peak up to
an error of $O(\log b)$ as $b$ grows. At the end of the paper they report on computations and ask \cite[Question 5.1]{ABHKK} whether for every block graph with $n$ vertices the sequence is
\begin{quote}
unimodal with peak between $\lfloor\frac{n}{3}\rfloor$ and $\lfloor\frac{n}{2}\rfloor$.
\end{quote}
We show that the answer is yes, and that for even $n$ the upper bound can be lowered by one.

\begin{theorem}\label{thm:main}
Let $G$ be a block graph with $n\ge3$ vertices. If $|c_k|$ is a largest term of the sequence $|c_0|,\dots,|c_{n-2}|$, then
\[
  \Bigl\lfloor\frac n3\Bigr\rfloor\le k\le\Bigl\lfloor\frac{n-1}2\Bigr\rfloor .
\]
For every $n\ge3$ both bounds are attained. The star has only one largest term, at $\fl{n/3}$, and the complete graph has only
one, at $\fl{(n-1)/2}$.
\end{theorem}

The smaller cases are trivial. For $n=2$ the only term is $|c_0|=1$ and both bounds are $0$, and for $n=1$ the sequence is empty.

Before this the peak was known for the families in \cite{ABHKK}, for windmill graphs up to $O(\log b)$. For all block graphs there is a manuscript by
Omar \cite{Omar} in a public repository, dated 8 December 2026. It proves that $k\le\fl{n/2}$ for every block graph, and this is one half of the
question. It also gives the lower bound $k\ge\fl{n/3}-2$ and, for trees, an upper bound that is smaller for large $n$, and it names the gap of $2$ at the lower end as open.

For trees the lower bound $\fl{n/3}$ can also be derived from a manuscript of 27 November 2026 in the public repository conjectura \cite{Conjectura}. It gives a
candidate proof of the conjecture of Collins and Shor. Its Theorem 7.3(b) compares the coefficients of a tree, after the division by powers of two, with those of the star, and if one replaces
$x$ by $x/2$ there, one gets $k\ge\fl{n/3}$. The manuscript does not state this consequence.

So new in Theorem~\ref{thm:main} are, for all block graphs, the exact lower bound $\fl{n/3}$, and the upper bound $\fl{(n-1)/2}$, which is sharper than $\fl{n/2}$ for even $n$.

Here is the idea of our proof. The matrix $D$ of a block graph has one positive eigenvalue $\rho$, and its other eigenvalues are
negative, say $-a_1,\dots,-a_{n-1}$. Imagine $n-1$ independent trials with the success probabilities $1/(1+a_i)$. Up to a common
factor and a small correction, $|c_k|$ is the probability of exactly $k$ successes. So the peak is close to the
expected number of successes, $\sum1/(1+a_i)$. For the upper bound we show that $\sum1/a_i\le n-1$. All this is already in \cite{Omar}: the formula for
$|c_k|$ in Lemma~\ref{lem:coef}, the trials, and the inequality, which is Lemma~\ref{lem:inverse} here. We prove these facts again, so that the paper can be read on its own.
From the inequality the manuscript gets the bound $\fl{n/2}$ with Jensen's inequality and a theorem of Darroch \cite{Darroch} on the most likely number of successes. We use
Newton's inequalities in their place and get $\fl{(n-1)/2}$. For
the lower bound we use that the expected number of successes exceeds the trace of $(I-D)^{-1}$ by exactly $1/(\rho-1)$, and the following
theorem.

\begin{theorem}\label{thm:trace}
For every block graph with $n\ge4$ vertices
\[
  \tr(I-D)^{-1}\ \ge\ \frac n3-\frac2{3(n-2)} ,
\]
and equality holds if and only if the graph is a star or $K_4$.
\end{theorem}

A forerunner of this theorem is \cite[Theorem 1.5]{Omar}. It says that among all block graphs with $n$ vertices the star alone has the largest trace of
$(I+L)^{-1}$, where $L$ is the block Laplacian, which we define in Section~\ref{sec:upper}. The manuscript gets its lower bound $\fl{n/3}-2$ from this. Theorem~\ref{thm:trace} is a statement
of the same kind with $-D^{-1}$ in place of $L$, because $\tr(I-D)^{-1}=n-\tr(I-D^{-1})^{-1}$.

The step from the expected number to the peak needs some care, because for the star the expected number is a little less than
$n/3$. This step is made in Section~\ref{sec:peak}. The upper bound is proved in Section~\ref{sec:upper}, and
Theorem~\ref{thm:trace} in Sections~\ref{sec:changes} to~\ref{sec:induction}. The induction uses three changes of a block graph: we take
away one of two vertices that lie in the same block and in no other, we take away all pendant vertices at a suitable
vertex, or we move pendant vertices from one vertex of a block to another vertex of this block.

\section{Preliminaries}\label{sec:pre}

A \emph{block} of a connected graph with at least two vertices is a maximal connected subgraph that has no cut vertex of its
own. We identify a block with its set of vertices. Let $G$ be a block graph with $n\ge2$ vertices. Two blocks have at most
one common vertex. A vertex is a cut vertex if and only if it lies in at least two blocks. We call a vertex \emph{simplicial} if it lies
in exactly one block, and \emph{pendant} if it has exactly one neighbor. A pendant vertex is simplicial, and its
block consists of two vertices. The star, the path and the complete graph with $n$ vertices are $K_{1,n-1}$, $P_n$ and
$K_n$.

For a block $B$ and a vertex $i\in B$ let $V_i^B$ be the set of all vertices whose nearest vertex in $B$ is $i$. Every path
from a vertex of $V_i^B$ to $B$ enters $B$ in $i$. So the sets $V_i^B$ with $i\in B$ form a partition of the vertex set, and
for two vertices $i\ne j$ of $B$ we have
\begin{equation}\label{eq:diff}
  d(i,u)-d(j,u)=
  \begin{cases}
    -1 & \text{if } u\in V_i^B,\\
    1 & \text{if } u\in V_j^B,\\
    0 & \text{for all other vertices } u.
  \end{cases}
\end{equation}
We use vectors that are indexed by the vertices. For a vector $z$ and a set $S$ of vertices we write $z(S)=\sum_{i\in S}z_i$, and
$\norm z^2=\sum z_i^2$. The sum of $z$ is the sum of all its entries. The vector $e_i$ has a $1$ at the vertex $i$ and is $0$ elsewhere,
$\one$ is the vector of ones, and $J$ is the matrix of ones.

The distance $d(u,w)$ is the number of blocks $B$ for which $u$ and $w$ lie in different sets $V_i^B$. So for every vector
$z$ with the sum $s$
\begin{equation}\label{eq:form}
  z\T Dz=\sum_{B}\Bigl(s^2-\sum_{i\in B}z(V_i^B)^2\Bigr),
\end{equation}
where $B$ runs through all blocks. If the vertex $i$ lies in exactly $b$ blocks, then
\begin{equation}\label{eq:back}
  \sum_{B\ni i}z(V_i^B)=z_i+(b-1)s,
\end{equation}
because $i$ lies in $V_i^B$ for each of these blocks, and every other vertex lies in $V_i^B$ for all of them but one.

Lin, Liu and Lu \cite[Theorem 3.2]{LLL} proved that $D$ has exactly one positive and $n-1$ negative eigenvalues. The next lemma repeats this with a short
proof and adds some simple consequences.

\begin{lemma}\label{lem:eig}
The matrix $D$ has exactly one positive eigenvalue $\rho$ and $n-1$ negative eigenvalues $-a_1,\dots,-a_{n-1}$. We have
$\rho\ge n-1$ and $\rho=a_1+\dots+a_{n-1}$. If $n\ge3$, then $I-D$ has exactly one negative eigenvalue, $1-\rho$, and all others are
positive. In particular $\det(I-D)<0$.
\end{lemma}

\begin{proof}
Let $z$ be a vector with sum $0$. By \eqref{eq:form}, $z\T Dz=-\sum_B\sum_{i\in B}z(V_i^B)^2\le0$. If this is $0$, then all
numbers $z(V_i^B)$ are $0$, and $z=0$ by \eqref{eq:back}. So the quadratic form of $D$ is negative definite on a space of dimension $n-1$, and $D$ has at
least $n-1$ negative eigenvalues. The trace of $D$ is $0$. Hence the last eigenvalue is positive, and it is the sum of the $a_i$. It is at least $\one\T D\one/n\ge n-1$, because all entries outside the
diagonal are at least $1$. The eigenvalues of $I-D$ are $1-\rho\le2-n$ and $1+a_i>0$.
\end{proof}

From now on we put $N=n-1$ and
\[
  Q(x)=\prod_{i=1}^{N}(x+a_i)=\sum_{k=0}^{N}q_kx^k,\qquad q_{-1}=0 .
\]
The first two claims of the next lemma are known. That the numbers $(-1)^{n-1}c_k$ with $k\le n-2$ are positive is \cite[Lemma 4.1]{ABHKK}, and that they form a log-concave
sequence, which is the second claim with $\ge$ in place of $>$, is in the proof of \cite[Theorem 4.2]{ABHKK}. The formula for $|c_k|$ is in the proof of \cite[Lemma 4.1]{ABHKK} and in \cite[Section 6]{Omar}.

\begin{lemma}\label{lem:coef}
For $0\le k\le n-2$ we have $|c_k|=\rho q_k-q_{k-1}>0$. For $1\le k\le n-3$ we have $|c_k|^2>|c_{k-1}|\,|c_{k+1}|$.
The quotients $q_{k-1}/q_k$ increase strictly with $k$, for $0\le k\le N$. For $0\le k\le n-3$ we have
$|c_{k+1}|/|c_k|<q_{k+1}/q_k$.
\end{lemma}

\begin{proof}
Since $\det(D-xI)=(-1)^n(x-\rho)Q(x)$, we have $(-1)^{n-1}c_k=\rho q_k-q_{k-1}$. Let $\sigma_j$ be the elementary symmetric function of degree
$j$ of $a_1,\dots,a_N$. Then $q_k=\sigma_{N-k}$, and $\rho=\sigma_1$ by Lemma~\ref{lem:eig}. For $j\ge1$ the product $\sigma_1\sigma_j$ is
positive and contains every term of $\sigma_{j+1}$ exactly $j+1\ge2$ times, so $\sigma_1\sigma_j>\sigma_{j+1}$. For $j=N-k$ this is
$\rho q_k>q_{k-1}$, which is the first claim. The polynomials $\det(D-xI)$ and $Q$ have only real roots. So Newton's inequalities hold for their coefficients, and they
give the second and the third claim. Finally
\[
  \frac{|c_{k+1}|}{|c_k|}=\frac{q_{k+1}}{q_k}\cdot\frac{\rho-q_k/q_{k+1}}{\rho-q_{k-1}/q_k},
\]
and the last numerator is positive and smaller than the last denominator by the first and the third claim.
\end{proof}

By the second claim the quotients $|c_{k+1}|/|c_k|$ decrease strictly. So if $|c_f|>|c_{f-1}|$ for some $f$ with $1\le f\le n-2$, then
$|c_0|<|c_1|<\dots<|c_f|$, and every largest term has an index $\ge f$. If $|c_{m+1}|<|c_m|$ for some $m$ with
$0\le m\le n-3$, then every largest term has an index $\le m$.

\section{The upper bound}\label{sec:upper}

The next inequality is in \cite[Section 6]{Omar}. There it follows from a formula for the inverse of $D$. We first give a proof without this formula, and then we
explain how the two are connected.

\begin{lemma}\label{lem:inverse}
$1/a_1+\dots+1/a_N\le n-1$.
\end{lemma}

\begin{proof}
Let $W$ be the space of the vectors with sum $0$. We order the $a_i$ so that $a_1\le\dots\le a_N$, and we let $a'_1\le\dots\le a'_N$ be the
eigenvalues of the quadratic form $-z\T Dz$ on $W$. They are positive. By Cauchy interlacing, $-a'_i$, the $i$-th largest eigenvalue of the form $z\T Dz$ on $W$, is at least
$-a_i$, the $(i+1)$-st largest eigenvalue of $D$. So $a'_i\le a_i$, and it is enough to show that $\sum1/a'_i=n-1$.

For a block $B$ let $U_B$ be the space of the real vectors $y=(y_i)_{i\in B}$ with sum $0$, and let $U$ be the orthogonal sum of all the
spaces $U_B$. The graph has $1+\sum_B(|B|-1)$ vertices, so $\dim U=n-1=\dim W$. We define a linear map $C\colon W\to U$, where the
entry of $Cz$ at $B$ and $i\in B$ is $z(V_i^B)$, and a linear map $E\colon U\to W$, where $(Ey)_i$ is the sum of the entries of $y$ at $B$ and $i$ over all
blocks $B$ that contain $i$. By \eqref{eq:form} we have $-z\T Dz=\norm{Cz}^2$ on $W$, and by \eqref{eq:back} we have $E(Cz)=z$. So $C$ is invertible, and
$E$ is its inverse. The sum of the $1/a'_i$ is the trace of $(C\T C)^{-1}=EE\T$, and this is the trace of $E\T E$. We take an orthonormal basis of $U$ that consists of orthonormal bases of the
spaces $U_B$. For each vector $y$ of this basis $\norm{Ey}=\norm y=1$. So the trace of $E\T E$ is $\dim U=n-1$.
\end{proof}

We now regard $E$ as a map from $U$ to the space of all vectors. The entry of $E\T z$ at $B$ and $i\in B$ is $z_i$ minus the mean of the numbers $z_j$ with $j\in B$. So
\[
  EE\T=L,\qquad L=\sum_B\Bigl(I_B-\frac1{|B|}J_B\Bigr),
\]
where $I_B$ and $J_B$ agree with $I$ and $J$ in the rows and columns of $B$ and are $0$ elsewhere. This matrix $L$ is the \emph{block Laplacian} of \cite{Omar}, and it is exactly the one in the formula of
Bapat and Sivasubramanian \cite{BS} for the inverse of $D$: the matrix $-D^{-1}$ is $L$ minus a positive semidefinite matrix of rank one. Lemma~\ref{lem:inverse} follows from this formula in two
lines, and this is the proof in \cite{Omar}. The numbers $1/a_i$ are the $n-1$ largest eigenvalues of $-D^{-1}$, so their sum is at most the sum of the $n-1$ largest eigenvalues
of $L$. Since $L$ is positive semidefinite and $L\one=0$, the latter sum is $\tr L=\sum_B(|B|-1)=n-1$.

\begin{proposition}\label{prop:upper}
Every largest term of $|c_0|,\dots,|c_{n-2}|$ has an index $k\le\fl{(n-1)/2}$.
\end{proposition}

\begin{proof}
Let $\varepsilon_k$ be the elementary symmetric function of degree $k$ of the numbers $1/a_1,\dots,1/a_N$. Then
$q_k=a_1\cdots a_N\,\varepsilon_k$. By Newton's inequalities the numbers $\varepsilon_k/\binom Nk$ have quotients
\[
  \frac{\varepsilon_{k+1}/\binom N{k+1}}{\varepsilon_k/\binom Nk}\le\frac{\varepsilon_1/N}{\varepsilon_0}=\frac1N\sum_{i=1}^N\frac1{a_i}\le1,
\]
where we have used Lemma~\ref{lem:inverse}. So $q_{k+1}/q_k\le\binom N{k+1}/\binom Nk=(N-k)/(k+1)$, and this is at most $1$ if $2k\ge N-1=n-2$. The smallest such integer is
$m=\fl{(n-1)/2}$. By Lemma~\ref{lem:coef} $|c_{k+1}|<|c_k|$ for $m\le k\le n-3$.
\end{proof}

\section{From the trace to the peak}\label{sec:peak}

Let $M=\sum_{i=1}^N1/(1+a_i)$. By Lemma~\ref{lem:eig},
\begin{equation}\label{eq:M}
  \tr(I-D)^{-1}=M-\frac1{\rho-1}\qquad(n\ge3).
\end{equation}

\begin{lemma}\label{lem:mode}
Let $f$ be an integer with $1\le f\le N$, and let $0\le\eta<1$. Suppose that $M\ge f-\eta$ and
\begin{equation}\label{eq:hyp}
  \rho\bigl(1-\eta(N-f+2)\bigr)>N-f+\eta .
\end{equation}
Then $\rho q_f>(\rho+1)q_{f-1}$. If $f\le n-2$, it follows that $|c_f|>|c_{f-1}|$.
\end{lemma}

\begin{proof}
The last conclusion holds because $|c_f|-|c_{f-1}|=\rho q_f-(\rho+1)q_{f-1}+q_{f-2}$.

For $p\in[0,1]^N$ let $X(p)$ be the number of successes in $N$ independent trials with the success probabilities
$p_1,\dots,p_N$, and let $T_k(p)$ be the probability that $X(p)=k$. If $p_i=1/(1+a_i)$ for all $i$, then $T_k(p)=q_k/Q(1)$, and the sum of the
$p_i$ is $M$.

\emph{Step 1.} Let $\mu=f-\eta$ and $\Phi(p)=\rho T_f(p)-(\rho+1)T_{f-1}(p)$. We show that $\Phi(p)>0$ for every
$p\in[0,1]^N$ with $\sum p_i=\mu$. On the compact set of these $p$ the function $\Phi$ has a minimum. We reduce to very special $p$ with an argument of Hoeffding \cite{Hoeffding}. Among
all minimum points we consider those with the largest number of coordinates in $\{0,1\}$, and among these we take one with the smallest sum of squares. It exists
by compactness. Suppose that it has two coordinates $p_i\ne p_j$ strictly between $0$ and $1$. The function $\Phi$ is symmetric and has degree one in each variable. So with the other coordinates fixed,
$\Phi=\alpha+\beta(p_i+p_j)+\gamma p_ip_j$ with constants $\alpha,\beta,\gamma$. If we replace $p_i$ by $p_i+s$ and $p_j$ by $p_j-s$, then $\Phi$ changes by
$\gamma(s(p_j-p_i)-s^2)$. Since we are at a minimum, this change is at least $0$ for all small $s$ of both signs, so $\gamma=0$. Then $s=(p_j-p_i)/2$ gives another minimum point, which has at least as many coordinates in $\{0,1\}$ and
a smaller sum of squares. This is a contradiction. Hence the coordinates of our minimum point that are strictly between $0$ and $1$ are all equal. Let $j$ coordinates be
$1$, let $N'$ coordinates be equal to some $\lambda$ with $0<\lambda<1$, and let the others be $0$. Then $j+N'\le N$ and $j+N'\lambda=\mu$.

If $N'=0$, then $\mu=j$, so $\eta=0$ and $j=f$. In this case $T_f=1$, $T_{f-1}=0$ and $\Phi=\rho>0$.

If $N'\ge1$, then $j<\mu\le f$. Put $f'=f-j\ge1$. Then $N'\lambda=f'-\eta>f'-1$, so $N'>f'-1$. Put $\delta=N'-f'\ge0$. Then
$\delta\le N-f$ and $\delta+\eta=N'(1-\lambda)>0$. Since $X(p)-j$ has a binomial distribution, $T_{f-1}>0$ and
\[
  \frac{T_f}{T_{f-1}}=\frac{N'-f'+1}{f'}\cdot\frac{\lambda}{1-\lambda}=\frac{(\delta+1)(f'-\eta)}{f'(\delta+\eta)},
\]
\[
  \frac{T_f}{T_{f-1}}-1=\frac{1-\eta-\eta(\delta+1)/f'}{\delta+\eta}\ge\frac{1-\eta(\delta+2)}{\delta+\eta}.
\]
Because $\delta\le N-f$, the assumption \eqref{eq:hyp} gives $\rho(1-\eta(\delta+2))>\delta+\eta$. So
$\Phi/T_{f-1}=\rho(T_f/T_{f-1}-1)-1>0$.

\emph{Step 2.} For $p\in(0,1)^N$ let $R(p)=T_{f-1}(p)/T_f(p)$. This function does not increase when one coordinate $p_i$ increases. To see
this, let $Y_k$ be the probability of $k$ successes in the other $N-1$ trials. Then $T_k=p_iY_{k-1}+(1-p_i)Y_k$, and the derivative of $R$ with respect to $p_i$ is
$(Y_{f-2}Y_f-Y_{f-1}^2)/T_f^2$, which is not positive by Newton's inequalities. Now let $p_i=1/(1+a_i)$ and $p^*=(\mu/M)p$. The sum of the coordinates of $p^*$ is $\mu$, and $0<p^*_i\le p_i$. By Step 1
$R(p)\le R(p^*)<\rho/(\rho+1)$, and this is the claim.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main} from Theorem~\ref{thm:trace}]
Let $f=\fl{n/3}$. For $n=3$ the graph is $P_3$ or $K_3$, the numbers $|c_0|,|c_1|$ are $4,6$ or $2,3$, and the largest one is at $1=f$. Let $n\ge4$. Then
$1\le f\le n-2$, and it is enough to check the assumptions of Lemma~\ref{lem:mode}. We have $\rho\ge n-1$ by Lemma~\ref{lem:eig}, and by \eqref{eq:M}
and Theorem~\ref{thm:trace}
\[
  M\ge\frac n3-\frac2{3(n-2)}+\frac1{\rho-1}.
\]

If $n=3f+1$, then $M>f+\frac13-\frac2{3(3f-1)}\ge f$. If $n=3f+2$, then $M>f+\frac23-\frac2{9f}\ge f$. In both cases we take $\eta=0$. The assumption \eqref{eq:hyp}
is $\rho>N-f$, and it holds because $\rho\ge n-1=N$.

If $n=3f$, then $f\ge2$ and $N-f=2f-1$. We take
\[
  \eta=\max\Bigl(0,\ \frac2{3(3f-2)}-\frac1{\rho-1}\Bigr).
\]
Then $0\le\eta<1$ and $M\ge f-\eta$. If $\eta=0$, then \eqref{eq:hyp} is $\rho>2f-1$, which holds because $\rho\ge3f-1$. If $\eta>0$, then
\[
  \eta(2f+1)=\frac{4f+2}{9f-6}-\frac{2f+1}{\rho-1}\le1-\frac{2f+1}{\rho-1},
\]
because $4f+2\le9f-6$ for $f\ge2$. Hence $\rho\bigl(1-\eta(2f+1)\bigr)\ge(2f+1)\rho/(\rho-1)>2f+1>2f-1+\eta$, and this is \eqref{eq:hyp}.

So $|c_f|>|c_{f-1}|$ in all cases, and every largest term has an index $\ge f$.
\end{proof}

\begin{proof}[Proof that the bounds in Theorem~\ref{thm:main} are attained]
For the complete graph we have $\det(D-xI)=(n-1-x)(-1-x)^{n-1}$, so $\rho=N$ and $q_k=\binom Nk$. Let $m=\fl{(n-1)/2}=\fl{N/2}\ge1$. Then $Nq_m>(N+1)q_{m-1}$, because
\[
  N(N-m+1)-(N+1)m=N^2+N-m(2N+1)\ge\frac N2>0 .
\]
So $|c_m|>|c_{m-1}|$, and with Proposition~\ref{prop:upper} the only largest term is $|c_m|$.

In the star the differences $e_i-e_j$ of two leaves are eigenvectors of $D$ for the eigenvalue $-2$, which therefore has multiplicity at least $n-2$. The other two eigenvalues are the roots of $x^2-2(n-2)x-(n-1)$. With
$s_k=\binom{n-2}k2^{n-2-k}$, and $s_k=0$ for $k<0$, this gives
\[
  |c_k|=(n-1)s_k+2(n-2)s_{k-1}-s_{k-2}\qquad(0\le k\le n-2).
\]
Let $f=\fl{n/3}$. We already know that every largest term has an index $\ge f$. If $n=3$, then $f=n-2$ and we are done. If $n\ge4$, then $f+1\le n-2$, and it is enough to show that the difference
\[
  |c_{f+1}|-|c_f|=(n-1)(s_{f+1}-s_f)+2(n-2)(s_f-s_{f-1})-(s_{f-1}-s_{f-2})
\]
is negative. We have $s_{k+1}/s_k=(n-2-k)/(2k+2)$ for $k\ge0$. So $s_{f-1}/s_{f-2}=(n-f)/(2f-2)>1$ if $f\ge2$, and $s_{f-1}=s_0>0=s_{f-2}$ if $f=1$. In both cases the last bracket is positive. We divide all numbers by
$s_f$, that is, we assume $s_f=1$.

If $n=3f$, then $s_{f+1}-s_f=-4/(2f+2)<0$ and $s_f-s_{f-1}=1-2f/(2f-1)<0$. If $n=3f+1$, then $s_{f+1}-s_f=-3/(2f+2)<0$ and
$s_f-s_{f-1}=0$. If $n=3f+2$, then
\[
  s_{f+1}-s_f=-\frac1{f+1},\quad s_f-s_{f-1}=\frac1{2f+1},\quad
  s_{f-1}-s_{f-2}=\frac{2f}{2f+1}\cdot\frac2{f+1},
\]
and the difference is
\[
  \frac{-(3f+1)(2f+1)+6f(f+1)-4f}{(f+1)(2f+1)}=-\frac{3f+1}{(f+1)(2f+1)}<0. \qedhere
\]
\end{proof}

It remains to prove Theorem~\ref{thm:trace}.

\section{Three changes of a block graph}\label{sec:changes}

For a block graph $G$ with at least three vertices and the distance matrix $D$ we write $\tau(G)=\tr(I-D)^{-1}$. By Lemma~\ref{lem:eig} the inverse exists.

\subsection{Taking away one of two twins}

\begin{lemma}\label{lem:schur}
Let $A$ be a symmetric matrix, $w$ one of its indices, and $A_w$ the matrix $A$ without the row and the column $w$. Suppose that $A$ and $A_w$ are
invertible, and let $x=A^{-1}e_w$. Then $x_w=\det A_w/\det A$ and
\[
  \tr A^{-1}-\tr A_w^{-1}=\norm x^2/x_w .
\]
\end{lemma}

\begin{proof}
The first formula is Cramer's rule. For $i,j\ne w$ the entry of $A_w^{-1}$ at $(i,j)$ is $(A^{-1})_{ij}-x_ix_j/x_w$. We take the sum over all
$i=j\ne w$.
\end{proof}

\begin{lemma}\label{lem:twins}
Let $G$ be a block graph with $n\ge4$ vertices, and let $w\ne w'$ be two simplicial vertices in the same block of $G$. Then $G-w$ is a block graph, its
distance matrix is $D$ without the row and the column $w$, and
\[
  \tau(G)\ge\tau(G-w)+\sqrt2-1 .
\]
\end{lemma}

\begin{proof}
The common block has at least three vertices, because otherwise $G$ would be $K_2$. So the first two claims are clear. Let $x=(I-D)^{-1}e_w$. We subtract the row $w'$ of the
equation $(I-D)x=e_w$ from the row $w$. Since $d(w,i)=d(w',i)$ for all $i\ne w,w'$ and $d(w,w')=1$, we get $2(x_w-x_{w'})=1$, that is
$x_{w'}=x_w-\frac12$. By Lemma~\ref{lem:eig} the determinants of $I-D$ and of this matrix without the row and the column $w$ are both negative, so $x_w>0$. By Lemma~\ref{lem:schur}
\[
  \tau(G)-\tau(G-w)=\frac{\norm x^2}{x_w}\ge\frac{x_w^2+(x_w-\frac12)^2}{x_w}=2x_w+\frac1{4x_w}-1\ge\sqrt2-1 . \qedhere
\]
\end{proof}

\subsection{Adding pendant vertices}

In the rest of this section and in Section~\ref{sec:kappa}, $G_1$ is a block graph with $n_1\ge3$ vertices, $D_1$ is its distance matrix, and $v$ is a vertex of
$G_1$. We define a vector $h$ by $h_i=d(v,i)+1$, and
\begin{equation}\label{eq:defs}
  g=-(I-D_1)^{-1}h,\qquad \beta=\one\T g-1,\qquad r=h\T g-2,\qquad \kappa=3\norm g^2-r .
\end{equation}
In other words, the numbers $g_i$ are given by the equations
\begin{equation}\label{eq:g}
  g_i-\sum_kd(i,k)g_k=-d(v,i)-1\qquad\text{for all vertices } i \text{ of } G_1 .
\end{equation}

\begin{lemma}\label{lem:pendant}
Let $G$ arise from $G_1$ by adding $m\ge1$ pendant vertices that are adjacent to $v$. Then $3+mr>0$ and
\[
  \tau(G)=\tau(G_1)+\frac m3+\frac{m\kappa}{3(3+mr)} .
\]
\end{lemma}

\begin{proof}
The vector $h$ contains the distances from a new vertex to the vertices of $G_1$, and two new vertices have the distance $2$. Let $p(x)$ and $p_1(x)$ be the polynomials $\det(xI-D)$ of $G$ and $G_1$. For $x$ near $1$ we take
the Schur complement of the block $xI-D_1$ and get
\[
  p(x)=p_1(x)\det\bigl((x+2)I+r(x)J\bigr),\qquad r(x)=-2-h\T(xI-D_1)^{-1}h,
\]
with the matrices $I$ and $J$ of size $m$. So $p(x)=p_1(x)(x+2)^{m-1}(x+2+mr(x))$. We have $r(1)=r$ and
$r'(1)=h\T(I-D_1)^{-2}h=\norm g^2$. By Lemma~\ref{lem:eig} $p(1)$ and $p_1(1)$ are negative, so $3+mr>0$. Since $\tau=p'(1)/p(1)$,
\[
  \tau(G)-\tau(G_1)=\frac{m-1}3+\frac{1+m\norm g^2}{3+mr}=\frac m3+\frac{3m\norm g^2-mr}{3(3+mr)} . \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:relations}
Let $v$ be simplicial in $G_1$, let $B$ be its block and $t=|B|$. For $j\in B$ we write $V_j$ for $V_j^B$.
\begin{enumerate}
\item[\textup{(a)}] $r=g_v+\beta$.
\item[\textup{(b)}] $g_j+g(V_j)=2g_v-1$ for every $j\in B$ with $j\ne v$. In particular $g_j=g_v-\frac12$ if $j$ is simplicial.
\item[\textup{(c)}] $\sum_{j\in B,\,j\ne v}g_j=(t-1)(2g_v-1)-(1+\beta-g_v)$.
\item[\textup{(d)}] $3g_l=g_p+\beta$ for every pendant vertex $l\ne v$ of $G_1$ with the neighbor $p$.
\item[\textup{(e)}] $r\ge t/(2t-1)>\frac12$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The equation \eqref{eq:g} for $i=v$ says that $\sum_kd(v,k)g_k=g_v+1$. So $h\T g=(g_v+1)+(1+\beta)$.

(b) We subtract the equation for $j$ from the equation for $v$ and use \eqref{eq:diff}. Since $V_v=\{v\}$, we get $g_v-g_j-(g(V_j)-g_v)=1$. If $j$ is simplicial, then
$V_j=\{j\}$.

(c) We add the equations (b) for all $j$. The sets $V_j$ with $j\ne v$ contain every vertex except $v$ once.

(d) We subtract the equation for $p$ from the equation for $l$. The difference $d(l,k)-d(p,k)$ is $1$ for $k\ne l$ and $-1$ for $k=l$. Since $v\ne l$, this gives
$g_l-g_p-(1+\beta-2g_l)=-1$.

(e) Let $G$ be $G_1$ with one new pendant vertex $w$ at $v$, and let $A=I-D(G)$. By the Schur complement the entry of $A^{-1}$ at $(w,w)$ is
$1/(1-h\T(I-D_1)^{-1}h)=1/(3+r)$, and $3+r>0$ by Lemma~\ref{lem:pendant}. Let $y=(3+r)A^{-1}e_w$. Then $y_w=1$, $Ay=(3+r)e_w$ and $y\T Ay=3+r$. The
matrix $D_1$ has nonnegative entries and is irreducible, so it has a positive eigenvector for its largest eigenvalue $\rho_1$. Let $u$ be this eigenvector, scaled so that its sum is $1$,
with the additional entry $u_w=0$. Then $u\T Au=(1-\rho_1)\norm u^2<0$. Let $z=y-(\one\T y)u$. This vector has the sum $0$ and $z_w=1$, and
\[
  z\T Az=3+r-2(\one\T y)(3+r)u_w+(\one\T y)^2\,u\T Au\le3+r .
\]
On the other hand, by \eqref{eq:form} $z\T Az=\norm z^2+\sum_{B'}\sum_{i\in B'}z(V_i^{B'})^2$, where $B'$ runs through the blocks of $G$. We have $\norm z^2\ge1+z_v^2$. The block $\{v,w\}$ contributes $1+1$. For the block $B$ the set of $v$ is
$\{v,w\}$, which contributes $(z_v+1)^2$, and the other $t-1$ numbers have the sum $-(z_v+1)$, so the sum of their squares is at least $(z_v+1)^2/(t-1)$. With $c=t/(t-1)$ we get
\[
  3+r\ge3+z_v^2+c(z_v+1)^2\ge3+\frac c{1+c}=3+\frac t{2t-1},
\]
because $c/(1+c)$ is the minimum of $z^2+c(z+1)^2$ over all real $z$.
\end{proof}

\subsection{Moving pendant vertices to a twin}

\begin{lemma}\label{lem:move}
Let $v_1\ne v_2$ be simplicial vertices in the same block of $G_1$, and suppose that $\kappa\ge0$ for $v=v_1$. For integers $a,b\ge0$ let $G(a,b)$ arise from
$G_1$ by adding $a$ pendant vertices adjacent to $v_1$ and $b$ pendant vertices adjacent to $v_2$. If $a,b\ge1$, then
\[
  \tau(G(a,b))>\tau(G(0,a+b)) .
\]
\end{lemma}

\begin{proof}
Let $h_1$ and $h_2$ be the vectors $h$ for $v_1$ and $v_2$. Two new vertices have the distance $2$ if they are adjacent to the same vertex, and $3$ otherwise. As in the proof
of Lemma~\ref{lem:pendant}, with $p_1(x)=\det(xI-D_1)$ and $m=a+b$, the polynomial $\det(xI-D)$ of $G(a,b)$ is $p_1(x)(x+2)^{m-2}F_{a,b}(x)$, where
\[
  F_{a,b}(x)=\bigl(x+2+ar_{11}(x)\bigr)\bigl(x+2+br_{22}(x)\bigr)-ab\,r_{12}(x)^2
\]
and
\[
  r_{ii}(x)=-2-h_i\T(xI-D_1)^{-1}h_i,\qquad r_{12}(x)=-3-h_1\T(xI-D_1)^{-1}h_2 .
\]
There is an automorphism of $G_1$ that exchanges $v_1$ and $v_2$ and fixes all other vertices. So $r_{11}=r_{22}$, and we write $r(x)$ for this function, as in the proof of Lemma~\ref{lem:pendant}. Then
\begin{gather*}
  F_{a,b}=F+ab\,q,\qquad F=F_{0,m}=(x+2)\bigl(x+2+m\,r(x)\bigr),\\ q(x)=r(x)^2-r_{12}(x)^2 .
\end{gather*}

We compute $r-r_{12}$. We have $h_1-h_2=D_1(e_{v_1}-e_{v_2})=-(e_{v_1}-e_{v_2})$. So $(xI-D_1)(h_1-h_2)=(x+1)(h_1-h_2)$, and $h_1\T(h_1-h_2)=-(1-2)=1$. Hence
\[
  r(x)-r_{12}(x)=1-h_1\T(xI-D_1)^{-1}(h_1-h_2)=1-\frac1{x+1}.
\]
From now on we take all functions at $x=1$. We write $r$ for $r(1)$ and $r'$ for $r'(1)=\norm g^2=(\kappa+r)/3$, where $g$ and $\kappa$ belong to $v=v_1$. The function $r(x)-r_{12}(x)$ has the value $\frac12$ and the derivative $\frac14$. So
$r(x)+r_{12}(x)$ has the value $2r-\frac12$ and the derivative $2r'-\frac14$, and
\[
  q=r-\frac14,\quad q'=\frac14\Bigl(2r-\frac12\Bigr)+\frac12\Bigl(2r'-\frac14\Bigr)=r'+\frac r2-\frac14,\quad
  \frac{F'}F=\frac13+\frac{1+mr'}{3+mr}.
\]
By Lemma~\ref{lem:relations}(e) $r>\frac12$, so $q>0$. By Lemma~\ref{lem:eig} the polynomials of $G(a,b)$, $G(0,m)$ and $G_1$ are negative at $1$, so $F_{a,b}>0$ and $F>0$. Therefore
\[
  \tau(G(a,b))-\tau(G(0,m))=\frac{F_{a,b}'}{F_{a,b}}-\frac{F'}F=\frac{ab\,(q/F)'}{1+ab\,q/F}
\]
has the sign of $q'/q-F'/F$. The fraction $(1+mr')/(3+mr)$ lies between $\frac13$ and $r'/r$. So it is enough to show that $q'/q>\frac23$ and $q'/q>\frac13+r'/r$.
With $3r'=\kappa+r$ we get
\begin{align*}
  12\bigl(q'-\tfrac23q\bigr)&=12r'-2r-1=4\kappa+2r-1>0,\\
  12\bigl(rq'-\tfrac13rq-r'q\bigr)&=2r^2-2r+3r'=\kappa+r(2r-1)>0. \qedhere
\end{align*}
\end{proof}

\section{Lower bounds for \texorpdfstring{$\kappa$}{kappa}}\label{sec:kappa}

As before, $G_1$ is a block graph with $n_1\ge3$ vertices. In this section $v$ is a simplicial vertex of $G_1$, $B$ is its block, $t=|B|$, and we put $\nu=n_1-2\ge1$.

\begin{lemma}\label{lem:two}
\begin{enumerate}
\item[\textup{(a)}] Let $t=2$. If $n_1\ge5$, or if $G_1$ is $P_3$, $K_{1,3}$ or $P_4$, then $\kappa\nu^2\ge6$ and $\kappa\nu>2r$.
\item[\textup{(b)}] Let $t=3$ and $n_1\ge4$, and suppose that exactly one of the other two vertices of $B$ is simplicial. Then $\kappa\nu^2\ge6$ and
$\kappa\nu>2r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Let $n_1\ge5$, so $\nu\ge3$.} Let $p$ be the neighbor of $v$, and write $x=g_v$ and $y=g_p$. Lemma~\ref{lem:relations}(c) and~(a) with $t=2$ give $\beta=3x-y-2$ and $r=4x-y-2$. The other $\nu$ vertices have the
$g$-sum $1+\beta-x-y=2x-2y-1$, so by the Cauchy-Schwarz inequality the sum of their $g_i^2$ is at least $(2x-2y-1)^2/\nu$. Let $\lambda\ge0$ and put $c=1+\lambda$ and $\sigma=3/\nu$. Then
\[
  \kappa-\lambda r\ge3x^2+3y^2+\sigma(2x-2y-1)^2-c(4x-y-2) .
\]
In terms of $x+y$ and $x-y$ the right side is
\[
  \tfrac32\bigl(x+y-\tfrac c2\bigr)^2+\bigl(\tfrac32+4\sigma\bigr)(x-y-s_0)^2+\mu(c,\sigma)
\]
with some real number $s_0$ and
\[
  \mu(c,\sigma)=\sigma+2c-\frac{3c^2}8-\frac{(4\sigma+\frac52c)^2}{6+16\sigma}.
\]
This follows from $x^2+y^2=\frac12(x+y)^2+\frac12(x-y)^2$ and $4x-y=\frac32(x+y)+\frac52(x-y)$. So $\kappa-\lambda r\ge\mu(1+\lambda,3/\nu)$. We may also leave out the term with $\sigma$ at the beginning, and
then we get $\kappa-\lambda r\ge\mu(1+\lambda,0)$.

For $\lambda=0$ we get $\kappa\ge\mu(1,0)=2-\frac38-\frac{25}{24}=\frac7{12}$, so $\kappa\nu^2\ge\frac{28}3>6$ if $\nu\ge4$. If $\nu=3$, then $\kappa\ge\mu(1,1)=\frac{21}8-\frac{169}{88}=\frac{31}{44}$ and
$\kappa\nu^2\ge\frac{279}{44}>6$. For the second claim let $\lambda=2/\nu$. Then $0<\lambda\le\frac23$, $\sigma=\frac32\lambda$, and a short computation gives
\[
  (6+24\lambda)\,\mu\bigl(1+\lambda,\tfrac32\lambda\bigr)=\tfrac72+13\lambda-\tfrac{17}2\lambda^2-9\lambda^3 .
\]
This is positive, because $\frac{17}2\lambda^2+9\lambda^3\le\lambda(\frac{17}3+4)<13\lambda$. So $\kappa>\lambda r=2r/\nu$.

\emph{The three small graphs.} For them $g$, $r$ and $\kappa$ are in Table~\ref{tab:small}. It is easy to check the equations \eqref{eq:g}. For $P_3$, $K_{1,3}$ and $P_4$ the number $\kappa\nu^2$ is
$26/3$, $38/3$ and $15944/1323$, and $2r$ is $8$, $5$ and $304/63$, which is less than the entry in the last column.

(b) Let $B=\{v,w_0,c_0\}$, where $w_0$ is simplicial and $c_0$ is a cut vertex, and write $x=g_v$ and $y=g_{c_0}$. By Lemma~\ref{lem:relations}(b) $g_{w_0}=x-\frac12$. Lemma~\ref{lem:relations}(c) and~(a) give
$\beta=4x-y-\frac52$ and $r=5x-y-\frac52$. The other $\nu-1\ge1$ vertices have the $g$-sum $1+\beta-x-(x-\frac12)-y=2x-2y-1$. Let $\lambda\ge0$ and $c=1+\lambda$. Then for $\sigma=3/(\nu-1)$, and also for $\sigma=0$,
\begin{equation}\label{eq:three}
  \kappa-\lambda r\ge3x^2+3\bigl(x-\tfrac12\bigr)^2+3y^2+\sigma(2x-2y-1)^2-c\bigl(5x-y-\tfrac52\bigr).
\end{equation}

For $\sigma=0$ the right side of \eqref{eq:three} is
\[
  6\Bigl(x-\frac{3+5c}{12}\Bigr)^2+3\Bigl(y+\frac c6\Bigr)^2+\frac38+\frac54c-\frac98c^2,
\]
and $\frac38+\frac54c-\frac98c^2=\frac12-\lambda-\frac98\lambda^2$. For $\lambda=0$ this shows that $\kappa\ge\frac12$, so $\kappa\nu^2\ge8$ if $\nu\ge4$. For $\nu\ge6$ and
$\lambda=2/\nu\le\frac13$ it shows that $\kappa-\lambda r\ge\frac1{24}$, so $\kappa\nu>2r$.

For general $\sigma$ the right side of \eqref{eq:three} is a quadratic polynomial in $x$ and $y$ with the minimum
\begin{gather*}
  \frac34+\frac52c+\sigma-\frac{(3+4\sigma)A_1^2-8\sigma A_1A_2+(6+4\sigma)A_2^2}{4(18+36\sigma)},\\
  A_1=3+5c+4\sigma,\quad A_2=c+4\sigma .
\end{gather*}
If $\nu=3$, then $\sigma=\frac32$. For $\lambda=0$ the minimum is $\frac23$, so $\kappa\nu^2\ge6$. For $\lambda=\frac23$ it is $\frac{25}{216}$. If $\nu=4$, then $\sigma=1$, and for
$\lambda=\frac12$ the minimum is $\frac{23}{96}$. If $\nu=5$, then $\sigma=\frac34$, and for $\lambda=\frac25$ it is $\frac{229}{750}$. So $\kappa>2r/\nu$ in these cases as well.

If $\nu=2$, then $G_1$ is the triangle $v,w_0,c_0$ with one pendant vertex adjacent to $c_0$. This is the graph $H_1$ in Table~\ref{tab:small}, with
$\kappa\nu^2=703/54$ and $2r=95/18<703/108$.
\end{proof}

\begin{table}[ht]
\caption{The small graphs in Lemma~\ref{lem:two}. In $P_3$ and $P_4$ the vertex $v$ is an end, and the entries of $g$ are listed along the path. In $K_{1,3}$ it is a leaf, and the order is $v$, the center, the other two
leaves. The graph $H_1$ is a triangle $v,w_0,c_0$ with a pendant vertex adjacent to $c_0$, and this is the order of the entries.}
\label{tab:small}
\centering
\begin{tabular}{lccccc}
\toprule
$G_1$ & $\nu$ & $g$ & $r$ & $\kappa$ & $\kappa\nu$\\
\midrule
$P_3$ & $1$ & $(5,2,3)/3$ & $4$ & $26/3$ & $26/3$\\
$K_{1,3}$ & $2$ & $(7,1,3,3)/6$ & $5/2$ & $19/6$ & $19/3$\\
$P_4$ & $2$ & $(75,22,13,30)/63$ & $152/63$ & $3986/1323$ & $7972/1323$\\
$H_1$ & $2$ & $(39,21,10,22)/36$ & $95/36$ & $703/216$ & $703/108$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:large}
Let $t\ge3$. Besides $v$ let $B$ contain exactly $T_0$ simplicial vertices and exactly $T_1$ cut vertices of $G_1$, where $T_0\in\{1,2\}$ and $T_1=t-1-T_0\ge1$. Suppose that for every
cut vertex $j\in B$ the set $V_j=V_j^B$ contains a pendant vertex of $G_1$ together with its neighbor. Then $\kappa>0$.
\end{lemma}

\begin{proof}
Put $\delta=2g_v-1$. By Lemma~\ref{lem:relations}(b) $g_j=\delta/2$ for each of the $T_0$ simplicial vertices $j\ne v$ of $B$. In all sums below $j$ runs through the $T_1$ cut vertices in $B$. Let
$W_j=\sum_{i\in V_j}g_i^2$. Lemma~\ref{lem:relations}(c) becomes
\begin{equation}\label{eq:delta}
  (2T_1+T_0+1)\,\delta=1+2\beta+2\sum_jg_j ,
\end{equation}
and since $g_v=(1+\delta)/2$ and $r=g_v+\beta$,
\[
  \kappa=\frac14+\delta+\frac34(1+T_0)\delta^2-\beta+3\sum_jW_j .
\]
Let $j$ be a cut vertex in $B$, let $l\in V_j$ be a pendant vertex, and let $p\in V_j$ be its neighbor. Since $v\notin V_j$, we have $l\ne v$, and $3g_l=g_p+\beta$ by Lemma~\ref{lem:relations}(d). If $p=j$, then
\[
  3W_j\ge3g_j^2+\frac13(g_j+\beta)^2=\frac{10}3\Bigl(g_j+\frac\beta{10}\Bigr)^2+\frac3{10}\beta^2 .
\]
If $p\ne j$, then $3W_j\ge3g_j^2+3g_p^2+\frac13(g_p+\beta)^2\ge3g_j^2+\frac3{10}\beta^2$ by the same identity for $p$. In both cases
\[
  3W_j\ge3y_j^2+\frac3{10}\beta^2,
\]
where $y_j=g_j+\beta/10$ in the first case and $y_j=g_j$ in the second. Let $e$ be the number of vertices $j$ in the first case, so $0\le e\le T_1$, and let $\theta=1/(2T_1+T_0+1)$. By \eqref{eq:delta}
\[
  \delta=\theta\Bigl(1+\Bigl(2-\frac e5\Bigr)\beta+2\sum_jy_j\Bigr).
\]
We put this into the linear term $\delta$ of $\kappa$, leave out the term with $\delta^2$, and use $3y_j^2+2\theta y_j\ge-\theta^2/3$. This gives
\[
  \kappa\ge\frac14+\theta-\frac{T_1\theta^2}3-Z\beta+\frac3{10}T_1\beta^2,\qquad Z=1-2\theta+\frac{e\theta}5 .
\]
Since $T_1\theta<\frac12$, the constant term is larger than $\frac14+\frac56\theta$. Moreover $\theta\le\frac14$, so $Z>0$. If $\beta\le0$, then $\kappa>0$. If $\beta>0$, then $\kappa>0$ as soon as
$Z^2\le\frac65T_1(\frac14+\frac56\theta)$. So it is enough to show that
\begin{equation}\label{eq:last}
  \Bigl(1-2\theta+\frac{T_1\theta}5\Bigr)^2\le T_1\Bigl(\frac3{10}+\theta\Bigr).
\end{equation}

Let $T_0=1$. Then $T_1=(1-2\theta)/(2\theta)$, and the left side of \eqref{eq:last} is $\frac{121}{100}(1-2\theta)^2$. So \eqref{eq:last} says that $\frac{121}{100}\cdot2\theta(1-2\theta)\le\frac3{10}+\theta$. If $\theta\ge\frac1{100}$, this holds because
$2\theta(1-2\theta)\le\frac14$ and $\frac{121}{400}<\frac{31}{100}$. If $\theta<\frac1{100}$, the left side is less than $\frac3{100}$.

Let $T_0=2$. Then $T_1=(1-3\theta)/(2\theta)$ and $\theta\le\frac15$, and the left side of \eqref{eq:last} is $(11-23\theta)^2/100$. So \eqref{eq:last} says that $2\theta(11-23\theta)^2/100\le(1-3\theta)(\frac3{10}+\theta)$. By the
inequality of the arithmetic and geometric means $46\theta(11-23\theta)^2\le(\frac{22}3)^3$, so the left side is at most $(\frac{22}3)^3/2300<0.172$. The right side is a concave function of $\theta$ with the
value $\frac3{10}$ at $0$ and the value $\frac15$ at $\frac15$, so it is at least $\frac15$ in between.
\end{proof}

\section{Proof of Theorem~\ref{thm:trace}}\label{sec:induction}

Let
\[
  \varphi(n)=\frac n3-\frac2{3(n-2)}\qquad(n\ge3).
\]
For $3\le n_1\le n$ we have
\begin{equation}\label{eq:step}
  \varphi(n)-\varphi(n_1)=\frac{n-n_1}3+\frac{2(n-n_1)}{3(n_1-2)(n-2)} .
\end{equation}
The star with $n\ge3$ vertices has the polynomial $\det(xI-D)=(x+2)^{n-2}(x^2-2(n-2)x-(n-1))$, so
\[
  \tau(K_{1,n-1})=\frac{n-2}3+\frac{6-2n}{6-3n}=\frac{n-2}3+\frac23-\frac2{3(n-2)}=\varphi(n).
\]
We show by induction that $\tau(G)>\varphi(n)$ for every block graph $G$ with $n\ge4$ vertices that is neither a star nor $K_4$. The induction is on $n$, and for fixed $n$ on the number of
cut vertices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85]
  \begin{scope}
    \node[dot] (a) at (0,0) {};
    \foreach \w/\x/\y in {b/0/0.8, c/-0.7/-0.45, d/0.7/-0.45} {\node[dot] (\w) at (\x,\y) {}; \draw (a)--(\w);}
    \node at (0,-1.35) {$K_{1,3}$};
    \node at (0,-1.95) {$1$};
  \end{scope}
  \begin{scope}[xshift=2.2cm]
    \node[dot] (a) at (-0.5,0.6) {};
    \node[dot] (b) at (0.5,0.6) {};
    \node[dot] (c) at (0.5,-0.4) {};
    \node[dot] (d) at (-0.5,-0.4) {};
    \draw (a)--(b)--(c)--(d)--(a) (a)--(c) (b)--(d);
    \node at (0,-1.35) {$K_4$};
    \node at (0,-1.95) {$1$};
  \end{scope}
  \begin{scope}[xshift=3.7cm]
    \node[dot] (a) at (0,0.1) {};
    \node[dot] (b) at (0.65,0.1) {};
    \node[dot] (c) at (1.3,0.1) {};
    \node[dot] (d) at (1.95,0.1) {};
    \draw (a)--(b)--(c)--(d);
    \node at (0.98,-1.35) {$P_4$};
    \node at (0.98,-1.95) {$68/63$};
  \end{scope}
  \begin{scope}[xshift=7cm]
    \node[dot] (a) at (0,0.6) {};
    \node[dot] (b) at (0,-0.4) {};
    \node[dot] (c) at (0.8,0.1) {};
    \node[dot] (d) at (1.55,0.1) {};
    \draw (a)--(b)--(c)--(a) (c)--(d);
    \node at (0.78,-1.35) {$H_1$};
    \node at (0.78,-1.95) {$19/18$};
  \end{scope}
  \begin{scope}[xshift=10.4cm]
    \foreach \k in {0,1,2,3,4} \node[dot] (n\k) at (90+72*\k:0.75) {};
    \draw (n0)--(n1)--(n2)--(n3)--(n4)--(n0) (n0)--(n2)--(n4)--(n1)--(n3)--(n0);
    \node at (0,-1.35) {$K_5$};
    \node at (0,-1.95) {$5/3$};
  \end{scope}
  \begin{scope}[xshift=12.1cm]
    \node[dot] (a) at (0,0.6) {};
    \node[dot] (b) at (0,-0.4) {};
    \node[dot] (c) at (0.8,0.1) {};
    \node[dot] (d) at (1.5,0.6) {};
    \node[dot] (e) at (1.5,-0.4) {};
    \draw (a)--(b)--(c)--(a) (d)--(c)--(e);
    \node at (0.75,-1.35) {$H_2$};
    \node at (0.75,-1.95) {$23/15$};
  \end{scope}
\end{tikzpicture}
\caption{The four block graphs with four vertices, and two with five vertices. The last line gives $\tau$. The bounds are $\varphi(4)=1$ and $\varphi(5)=13/9$.}
\label{fig:small}
\end{figure}

For $n=4$ the claim is in Figure~\ref{fig:small}. Let $n\ge5$, and let $G$ be a block graph with $n$ vertices that is not a star.

\subsection*{Case 1: some block of $G$ contains two simplicial vertices $w$ and $w'$}
If $n\ge6$, then $\tau(G-w)\ge\varphi(n-1)$ by induction, and Lemma~\ref{lem:twins} and \eqref{eq:step} give
\[
  \tau(G)-\varphi(n)\ge\sqrt2-1-\frac13-\frac2{3(n-2)(n-3)}\ge\sqrt2-1-\frac7{18}>0 .
\]
If $n=5$, then $G-w$ is one of the first four graphs in Figure~\ref{fig:small}. If it is $P_4$ or $H_1$, then $\tau(G)\ge\frac{19}{18}+\sqrt2-1>1.46>\varphi(5)$ by Lemma~\ref{lem:twins}. If it is $K_4$, then $G=K_5$. If it is $K_{1,3}$, then
$w'$ is one of the leaves, and $G=H_2$. In these two cases $\tau(G)>\varphi(5)$ by Figure~\ref{fig:small}.

\subsection*{Case 2: every block of $G$ contains at most one simplicial vertex}
Let $G^-$ be the graph that is left when we take away all pendant vertices of $G$. It is connected, and its blocks are the blocks of $G$ that contain no pendant vertex. It has at least two vertices, because
otherwise $G$ would be a star. Let $B_0$ be a block of $G^-$ in which at most one vertex lies in another block of $G^-$. (If $G^-$ has more than one block, this is an end block.) If there is such a vertex, we call it $c_0$. If there is none, let
$c_0$ be any vertex of $B_0$ that is a cut vertex of $G$. It exists, because $|B_0|\ge2$ and at most one vertex of $B_0$ is simplicial in $G$. In both cases $c_0$ is a cut vertex of $G$.

Let $t=|B_0|$. If a vertex of $B_0$ is simplicial in $G$, we call it $w_0$. There is at most one such vertex. Every vertex of $B_0$ other than $c_0$ and $w_0$ is a cut vertex of $G$, and its blocks other than $B_0$ are pendant edges. So
it has at least one pendant neighbor (Figure~\ref{fig:block}). If $t=2$, there is no $w_0$, because a simplicial vertex in a block with two vertices is pendant and does not belong to $G^-$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
  \node[dot,label=75:$c_0$] (c) at (0:1.3) {};
  \node[dot,label=72:$v_1$] (a) at (72:1.3) {};
  \node[dot,label=above:$v_2$] (b) at (144:1.3) {};
  \node[dot,label=below:$v_3$] (d) at (216:1.3) {};
  \node[dot,label=below:$w_0$] (w) at (288:1.3) {};
  \draw (c)--(a)--(b)--(d)--(w)--(c) (c)--(b)--(w)--(a)--(d)--(c);
  \draw (a)--++(20:0.9) node[small dot] {};
  \draw (a)--++(124:0.9) node[small dot] {};
  \draw (b)--++(144:0.9) node[small dot] {};
  \draw (d)--++(175:0.9) node[small dot] {};
  \draw (d)--++(215:0.9) node[small dot] {};
  \draw[dashed] (c)--(2.6,0.7) (c)--(2.6,-0.7);
  \node at (3.4,0) {rest of $G$};
\end{tikzpicture}
\caption{The block $B_0$ in Case 2, here with $t=5$. The vertices other than $c_0$ and $w_0$ have only pendant neighbors outside $B_0$. The vertex $w_0$ can be missing.}
\label{fig:block}
\end{figure}

\subsection*{Case 2a: $t=2$, or $t=3$ and $w_0$ exists}
Let $v$ be the vertex of $B_0$ other than $c_0$ and $w_0$, let $m\ge1$ be the number of its pendant neighbors, and let $G_1$ be the graph without these $m$ vertices, with
$n_1=n-m$ vertices. In $G_1$ the vertex $v$ lies only in $B_0$, and $c_0$ is still a cut vertex. So $n_1\ge3$ if $t=2$, and $n_1\ge4$ if $t=3$. We have $\tau(G_1)\ge\varphi(n_1)$. If $n_1\ge4$, this is the induction hypothesis together with the values for the star and for $K_4$. If $n_1=3$, then $G_1=P_3$, because $c_0$ is a cut
vertex, and $P_3$ is a star.

We can use Lemma~\ref{lem:two}. For $t=3$ this is clear. For $t=2$ and $n_1=4$ the graph $G_1$ has the pendant vertex $v$, so it is $K_{1,3}$, $P_4$ or $H_1$. If it were $H_1$, then the two simplicial vertices of its triangle would be simplicial in
$G$, which is not possible in Case 2. So with $\nu=n_1-2$ we have $\kappa\nu^2\ge6$ and $\kappa\nu>2r$, and therefore
\[
  \kappa\,\nu(\nu+m)>6+2mr=2(3+mr).
\]
Since $3+mr>0$, Lemma~\ref{lem:pendant} and \eqref{eq:step} give
\[
  \tau(G)=\tau(G_1)+\frac m3+\frac{m\kappa}{3(3+mr)}>\varphi(n_1)+\frac m3+\frac{2m}{3\nu(\nu+m)}=\varphi(n).
\]

\subsection*{Case 2b: $t\ge4$, or $t=3$ and there is no $w_0$}
Then $B_0$ contains two vertices $v_1$ and $v_2$ other than $c_0$ and $w_0$. Let $a,b\ge1$ be the numbers of their pendant neighbors, and let $G_1$ be the graph without these $a+b$ vertices. In $G_1$ the vertices $v_1$ and $v_2$ lie only in $B_0$,
and $G=G(a,b)$ in the notation of Lemma~\ref{lem:move}.

We apply Lemma~\ref{lem:large} to $G_1$, $v=v_1$ and $B=B_0$. The simplicial vertices of $G_1$ in $B_0$ other than $v_1$ are $v_2$ and, if it exists, $w_0$. So $T_0$ is $1$ or $2$, and $T_1\ge1$ because of $c_0$. Let $j\in B_0$ be a cut vertex of $G_1$. The vertices in $V_j$ lie in the same
blocks in $G_1$ and in $G$. Let $l$ be a vertex of $V_j$ at the largest distance from $j$, and let $p$ be its neighbor on a shortest path to $j$. Then $p\in V_j$. Let $B'$ be the block that contains $l$ and $p$. All vertices of $B'$ other than $p$ have the same
distance from $j$ as $l$. None of them is a cut vertex, because otherwise $V_j$ would contain a vertex at a larger distance from $j$. So they are simplicial in $G$, and in Case 2 there is only one of them. Hence $B'=\{l,p\}$, and $l$ is a pendant vertex. So
the assumption of Lemma~\ref{lem:large} holds, and $\kappa>0$ for $v=v_1$.

By Lemma~\ref{lem:move} $\tau(G)>\tau(G(0,a+b))$. The graph $G(0,a+b)$ has $n$ vertices and one cut vertex less than $G$, because $v_1$ is no longer a cut vertex. It is not a star, because it contains the block $B_0$ with at least three vertices, and it is not $K_4$. By the
induction hypothesis $\tau(G(0,a+b))>\varphi(n)$. This completes the proof of Theorem~\ref{thm:trace}, and with it that of Theorem~\ref{thm:main}. \qed

\section{Computations}\label{sec:computations}

The proofs above do not use a computer. The numbers in Table~\ref{tab:small}, in Figure~\ref{fig:small} and in the proofs of Section~\ref{sec:kappa} can be checked by hand. As an additional test there are three programs. The two Python programs are ancillary files of this paper, and all
three programs are in the repository \url{https://github.com/dylanireland/block-graph-distance-peak}.

\begin{itemize}
\item \file{verify.py} (Python 3 without other packages, about five seconds) makes all block graphs with at most $9$ vertices and checks Theorem~\ref{thm:main} for them from the definitions, with integers only, and
Theorem~\ref{thm:trace}. It checks the statements of the lemmas in Sections~\ref{sec:upper}, \ref{sec:changes} and~\ref{sec:kappa} for all block graphs with at most $7$ vertices, tests
Lemma~\ref{lem:mode} on random fractions, and recomputes the numbers in Table~\ref{tab:small}, in Figure~\ref{fig:small} and in Section~\ref{sec:kappa}. It also carries out the induction of Section~\ref{sec:induction} step by step for every block graph with $5$ to $8$ vertices.
\item \file{second\_check.py} (Python 3, about four seconds) shares no code with the first program. It recognizes block graphs by a theorem of Howorka \cite{Howorka}: a connected graph is a block graph if and only if among the
sums $d(p,q)+d(r,s)$, $d(p,r)+d(q,s)$, $d(p,s)+d(q,r)$ the two largest are equal for any four vertices. It checks both theorems for all labeled block graphs with at most $6$ vertices and for $324$ random block graphs with
$7$ to $24$ vertices.
\item \file{search.cpp} (C++) checks Theorem~\ref{thm:main} in exact integers for all block graphs with a given number of vertices. This was done up to $22$ vertices, where there are $5{,}586{,}976{,}572$ block graphs. The
numbers of graphs agree with the sequence A035053 in \cite{OEIS}. For smaller $n$ the program also counts how often each index is the place of a largest coefficient. For $n\le11$ these counts agree with those of \file{verify.py}.
\end{itemize}

\section{Questions}\label{sec:questions}

The star is a tree, so for trees the lower bound in Theorem~\ref{thm:main} cannot be improved. The upper bound can, for large $n$: the manuscript \cite{Omar} gives $k\le\lceil(1-1/\sqrt3)n\rceil$ for trees, and $1-1/\sqrt3$ is about $0.423$. According
to \file{search.cpp} the answer to the following question is yes for $n\le22$.

\begin{question}
Among all trees with $n$ vertices, does the path have its largest coefficient at the largest index?
\end{question}

For the coefficients after the division by powers of two the same question is asked in \cite[Section 12]{Conjectura}, and the answer yes is given there for many $n$.

If $n$ is not of the form $3f+2$, the star need not be the only block graph that attains the bound $\fl{n/3}$. For small $n$ there are many others: the bound is attained by $36$ of the $59$ block graphs with
$7$ vertices and by $458$ of the $496$ block graphs with $9$ vertices. But their share falls quickly: with $16$ vertices the bound is attained by only $255$ of the $2{,}354{,}932$ block graphs. For $n=5$, $8$, $11$,
$14$ and $17$ the star is the only one, again according to \file{search.cpp}.

\begin{question}
Let $n\ge5$ have the form $3f+2$. Is the star the only block graph with $n$ vertices that has a largest coefficient at $\fl{n/3}$?
\end{question}

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}